\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The One-Sided AND Complexity of Binary Inner Product},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F_2}
\newcommand{\IP}{\operatorname{IP}}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\lean}[1]{\texttt{\small #1}}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont The One-Sided AND Complexity\\[2pt]of Binary Inner Product}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How many ideal AND calls are needed to compute the inner product of
two $m$-bit strings with perfect privacy? Alice receives the result
of every AND and the final inner product modulo two. Bob receives
no output. The parties may interact freely.

We prove that every perfectly secure protocol using at most $q$
calls satisfies
\[
                         2^m+1\le 2(3/2)^q.
\]
This gives a lower bound of $1.709511\ldots\,m-O(1)$, even for
adaptive calls. It matches the leading coefficient in the upper
bound of Aggarwal, Gupta, Mukherjee, Nguyen and Obremski, who proved
a lower bound of $1.293815\ldots\,m+\Omega(\log m)$.

For the lower bound we attach a random mark to each call after the
protocol ends. Fixing the marks and public messages separates the
two parties' possible views. Each party assigns probabilities to
the marks using only its own view. If a string of marks occurs
with probability $r$ given the execution, the two probabilities
assigned to it multiply to $(2/3)^q r^2$. Privacy and the geometry
of inner product let us sum this identity over all marked transcripts.

We also give a single layer of nonadaptive calls using
$(m+\tfrac32\log_2 m)/\log_2(3/2)+O(1)$ ANDs and no ordinary
messages. The construction uses sets of columns with exactly one
nonzero linear dependence. This reduces the additive term in the
earlier recursive upper bound from $O((\log m)^2)$ to $O(\log m)$.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a study of open problems in secure computation
with OpenAI's Codex. He asked for an independent assessment of the
proposed bounds for inner product and a comparison with the recent
work of Aggarwal and coauthors. He requested a formal proof covering
both the lower bound and the security of the construction.

OpenAI's GPT-6.3 Astra proposed the random marks, an information-theoretic
lower bound and the one-layer protocol. Codex developed the finite-sum
proof presented here, wrote the manuscript and formalized the results
in Lean. Separate model sessions checked the arguments, including
replay of adaptive executions and privacy of the masks.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Can interaction reduce the number of one-sided AND calls needed
for private inner product? Alice holds $x\in\F^m$, Bob holds
$y\in\F^m$, and only Alice learns $\IP_m(x,y)=x^\top y$.
The parties have independent private randomness and can exchange
arbitrary messages. In one ideal AND call they supply bits $a$ and
$b$ and Alice receives $ab$. Bob receives nothing. We require
perfect correctness and perfect privacy against either passive party.

Let $T(m)$ be the minimum worst-case number of AND calls. Beimel
and Malkin~\cite[Example~4.2]{BM} gave a randomized protocol with
$2m$ calls and showed that the deterministic cost is exponential.
Aggarwal, Gupta, Mukherjee, Nguyen and Obremski~\cite[Theorem~5.3
and proof of Theorem~6.6]{AGMNO} proved
\[
  1.293815\ldots\,m+\Omega(\log m)
  \ \le\ T(m)\ \le\ \frac{m}{\log(3/2)}+O((\log m)^2).
\]
Here and throughout, $\log$ has base two. We prove that the
coefficient in their upper bound is optimal.

\begin{theorem}\label{thm:main}
Put $C=\log(3/2)$. Let $L(m)$ be the minimum number of calls in
one nonadaptive layer with no ordinary messages, deterministic
queries by Alice and a uniform finite random seed for Bob.
For every $m\ge 1$,
\[
 \frac{\log(2^m+1)-1}{C}
 \ \le\ T(m)\ \le\ L(m)\ \le\
 \frac{m+\tfrac32\log m+20}{C}+3 .
\]
In particular,
\[
 \lim_{m\to\infty}\frac{T(m)}m
 =\lim_{m\to\infty}\frac{L(m)}m
 =\frac{1}{\log(3/2)}=1.709511\ldots .
\]
\end{theorem}

The lower bound allows each party to use its entire view to
decide what to do next. The upper bound concerns the number of
calls. We place no restriction on local computation.

\pa{Why random marks help}
A public transcript alone leaves a difficulty for a rectangle
argument. When Alice submits one, her next action can depend on
Bob's private bit. Recording just these positions and their
answers would specify Alice's entire selection. We record Bob's
bit at every selected call and, independently, at each unselected
call with probability $1/2$. All other positions get a star.
Alice can reconstruct her answers from these marks. Bob can check
every numerical mark without knowing Alice's selections.

For a fixed transcript and marks, the surviving inputs and tapes
form a rectangle. On each row of its input rectangle the inner
product is constant, so its area is at most $2^m$. To use this
small area we must also control the weights of the rectangles,
since one execution can contribute to many of them. We give
each party a probability distribution on marks computed solely
from its view. The distributions are chosen so that each call
contributes the same factor $3/2$ to the ratio of the squared
likelihood to the product of the predictions. The two privacy
conditions let us sum this identity over rectangles.

\pa{Eliminating the recursive call}
The protocol of Aggarwal et al.~\cite[Section~6]{AGMNO} lets
Alice select a basis from a list of mask vectors. The selected masks
are independent uniform bits. The parties then compute a smaller
inner product to remove the sum of these masks. We choose a
minimally dependent set of columns instead. For example, the three
columns $u,v,u+v$ for independent $u,v$ give masks of the form
$(r,s,r+s)$, with $r,s$ independent uniform bits. They hide
everything but parity and already sum to zero. We show that
enough such sets exist to encode every input in one layer.

\pa{Related work}
The lower bound uses local replay as in the consistency argument
of Aggarwal et al.~\cite[Lemma~4.4 and Appendix~B.2]{AGMNO}.
Their proof counts traces of faces of the Boolean cube that
represent output fibers. We extend the transcript with random
marks and compare masses of full views. The idea of measuring how much an auxiliary random
variable tells each party about the other is central to
Prabhakaran and Prabhakaran's region of tension for secure
sampling~\cite[Definition~2.2 and Section~V]{PP}. In our setting
the arguments to each AND can depend on earlier private answers.
We work directly with the probabilities of the marked executions.
Narayanan, Prabhakaran and Prabhakaran~\cite[Section~5]{NPP} use
secure zero-communication reductions to obtain lower bounds for
oblivious transfer.

\section{Model and local views}\label{sec:model}

We use the model of~\cite[Section~3.1]{AGMNO}. The private tapes
$R_A,R_B$ have finite supports and arbitrary probability laws
$\alpha,\beta$. The tapes are independent of each other and of
the inputs. A local record is an input and a tape in its support.
Fixing both records determines the execution.

A protocol is a finite tree. At a public message node the designated
party sends a bit determined by its record and the history it has
seen. The bit selects the next node. At an AND node each party
submits a bit determined by its local history and record. Only Alice
learns their product. The next node is public, and Alice may use
the product in all her later decisions. At a leaf Alice produces
her output. An arbitrary finite message can be encoded by a sequence
of bits. For fixed $m$, a terminating protocol has only finitely
many executions because there are finitely many record pairs.

The public transcript $c$ specifies all messages, the positions of
the AND calls and termination. Write $o$ for the sequence of
AND answers. The views are
\[
           V_A=(x,R_A,c,o), \qquad V_B=(y,R_B,c).
\]
These data determine each party's own actions, including its inputs
to the ideal calls. Correctness requires Alice to output $x^\top y$
for every pair of records. Perfect privacy requires both of the
following equalities of distributions.
\begin{itemize}
\item At fixed $x,R_A$, the law of $(c,o)$ over $R_B$ is the same
for $y$ and $y'$ whenever $x^\top y=x^\top y'$.
\item At fixed $y,R_B$, the law of $c$ over $R_A$ is the same
for every $x$.
\end{itemize}
The cost is the maximum number of AND calls over all input and
tape pairs. If that maximum is $q$, pad each shorter execution with
calls on $(0,0)$ to length $q$. The number of padding positions is
determined by the public transcript and their answers are fixed.
This preserves both privacy equalities and correctness.

\section{A lower bound for adaptive protocols}\label{sec:lower}

Fix a perfectly secure protocol of cost $q$. We prove
\begin{equation}\label{eq:lower}
                          2^m+1\le 2(3/2)^q .
\end{equation}
First we separate the records consistent with a marked execution.
We then bound the mass of each marked transcript using the two
parties' predictions and sum over all of them.

\subsection{Replay with marks}

After the execution, independently at each call, choose a mark
$\ell\in\{*,0,1\}$ according to the rule
\[
 \ell =
 \begin{cases}
 b & \text{if }a=1,\\
 *\text{ or }b\text{ with equal probability} & \text{if }a=0.
 \end{cases}
\]
A description $z=(c,\ell_1,\ldots,\ell_q)$ consists of the public
transcript and all marks. The parties never receive the marks.

For a proposed description, Alice replays her part of the protocol
from her record. She checks each message she would send against $c$.
At a numerical mark $\ell$ she takes $a\ell$ as the answer.
At a star she requires $a=0$ and takes zero as the answer.
Bob checks his own outgoing messages and requires $b=\ell$ at every
numerical mark. At a star he imposes no condition. Both follow the
schedule in $c$ through termination, including the padding convention.

Let $I_z,J_z$ be the sets of records that pass Alice's and Bob's
checks, respectively. Each such record determines a full local
view by replay. For fixed $z$ distinct records of a party give
distinct views, since a view contains the record itself.

\begin{lemma}\label{lem:replay}
A pair of records can produce $z$ with positive probability exactly
when it belongs to $I_z\times J_z$. On this product the replayed
views are the actual views.
\end{lemma}
\begin{proof}
Every execution producing $z$ passes the checks. Conversely,
fix two passing records. Proceed in order through the proposed
transcript. If the local histories so far agree with the two
replays, the next public message agrees by the sender's check.
At an AND call both parties submit the same bits as in replay.
A star implies $a=0$, and a numerical mark agrees with $b$.
In either case Alice's reconstructed answer is $ab$ and the mark
has positive probability. This proves the induction, including
all actions that depend on earlier answers. The chosen marks
jointly have positive probability by independence after execution.
\end{proof}

Let $X_z$ and $Y_z$ be the distinct inputs appearing in $I_z$
and $J_z$. Write $N=2^m$.
\begin{lemma}\label{lem:rectangle}
For every description, $|X_z|\,|Y_z|\le N$.
\end{lemma}
\begin{proof}
We can assume both sets are nonempty. For each $x\in X_z$, fix
one passing Alice record with input $x$. By Lemma~\ref{lem:replay}
this record gives the same Alice view for every passing Bob record.
Correctness makes $x^\top y$ constant over $y\in Y_z$.
Fix $y_0\in Y_z$. Every $y-y_0$ is therefore orthogonal to
$\operatorname{span}(X_z)$. If this span has dimension $d$, then
$|X_z|\le 2^d$ and $|Y_z|\le 2^{m-d}$.
\end{proof}

\subsection{Predicting a mark from either view}

Given her view, Alice knows $a$ and $d=ab$ at a call. If $a=1$,
she predicts mark $d$ with probability one. If $a=0$, she assigns
probabilities $1/2,1/4,1/4$ to $*,0,1$. Bob knows $b$ and
assigns probability $1/3$ to $*$ and $2/3$ to $b$. Predictions
are distributions used in the proof. They need not be the
conditional laws of the marks given the views.

For each possible realized mark the following three numbers are
its true probability given the call inputs, Alice's prediction
and Bob's prediction.
\[
 \begin{array}{c|ccc}
   \text{case}&\text{true}&\text{Alice}&\text{Bob}\\ \hline
   a=1,\ \ell=b & 1   &1   &2/3\\
   a=0,\ \ell=* & 1/2 &1/2 &1/3\\
   a=0,\ \ell=b & 1/2 &1/4 &2/3
 \end{array}
\]
The two rows with $\ell=b$ give the same ratio of the squared
true probability to Alice's prediction, namely one. The star row
gives $1/2$. Assigning Bob's two probabilities in proportion to
these ratios makes the overall factor constant.

Take products of the local predictions over the $q$ calls. For a
fixed $z$, let $\pi_i$ be Alice's prediction for its string of
marks at the replayed view of $i\in I_z$. Define $\rho_j$
similarly for $j\in J_z$. Write $r_{ij}$ for the probability of
this string given the execution on $(i,j)$. The table gives
\begin{equation}\label{eq:ratio}
                r_{ij}^2=(3/2)^q\,\pi_i\rho_j .
\end{equation}
The multiplication uses independence of the extra coins once the
records are fixed. The inputs to different AND calls may be
arbitrarily dependent.

\subsection{What privacy implies about the masses of views}

Give each input pair $(x,y)$ weight $w(x)$, where
\[
        w(x)=1+\ind{x=0},\qquad D=\sum_{x\in\F^m}w(x)=N+1.
\]
Include the private tape probabilities in all masses. Thus the
total mass is $ND$. Doubling the weight of the zero row accounts
for the fact that its one output fiber is twice the size of
either fiber in a nonzero row.

Fix a description of positive mass. Suppress $z$ and put
$s=|X_z|$, $t=|Y_z|$. For $i=(x_i,\sigma_i)\in I_z$ and
$j=(y_j,\tau_j)\in J_z$, the second coordinates $\sigma_i,\tau_j$ are
tapes. Set
\[
   u_i=\alpha(\sigma_i),\quad v_j=\beta(\tau_j),\quad w_i=w(x_i),
   \qquad \mu=\sum_{i\in I_z}u_i,\quad \nu=\sum_{j\in J_z}v_j .
\]
The same tape may occur with several inputs. Write $P_i$ and
$Q_j$ for the masses of the two full views obtained by replay.
These masses sum over all executions giving that view, with
no restriction on the marks.

\begin{lemma}\label{lem:privacy}
For every $i\in I_z$ and $j\in J_z$,
\begin{equation}\label{eq:privacy}
           N\nu w_i^2 u_i\le 2t P_i,\qquad
           D\mu v_j\le s Q_j .
\end{equation}
\end{lemma}
\begin{proof}
Fix $i$. Let $f_i(y)$ be the probability over Bob's tape that this
Alice record yields the specified Alice view on input $y$. Then
\[
             P_i=w_i u_i\sum_y f_i(y),\qquad
             \sum_{y\in Y_z} f_i(y)\ge \nu .
\]
The second inequality counts all passing Bob records, using
Lemma~\ref{lem:replay}. They all give the same output for $x_i$.
Privacy makes $f_i$ constant on the entire fiber of $y$'s with
that output. Its value there is at least $\nu/t$. The fiber has
$Nw_i/2$ elements, since a nonzero linear form is balanced
and the zero form is constant. This proves the first inequality.

Now fix $j$. Let $g_j(x)$ be the probability over Alice's tape
of the specified Bob view. Again replay gives
$\sum_{x\in X_z}g_j(x)\ge\mu$. Privacy makes $g_j$ constant
on all $N$ inputs. Consequently
\[
                   Q_j=v_j\sum_x w(x)g_j(x)
                        \ge v_jD\mu/s . \qedhere
\]
\end{proof}

\subsection{Summing over descriptions}

The mass $p_z$ of the description and the two sums weighted by
local predictions are
\[
 p_z=\sum_{i,j} w_i u_i v_j r_{ij},
 \qquad
 A_z=\sum_i P_i\pi_i,\qquad B_z=\sum_j Q_j\rho_j ,
\]
where $i,j$ range over $I_z,J_z$. The formula for $p_z$ uses
Lemma~\ref{lem:replay} and independence of the private tapes.

\begin{lemma}\label{lem:cell}
Every positive-mass description satisfies
\[
                    D p_z^2\le 2(3/2)^q A_z B_z .
\]
\end{lemma}
\begin{proof}
Multiply the inequalities in~\eqref{eq:privacy} and use
$st\le N$ from Lemma~\ref{lem:rectangle}. Canceling $N$ gives
\[
             D\mu\nu w_i^2 u_i v_j\le 2 P_iQ_j .
\]
Multiply by $u_i v_j r_{ij}^2$ and apply~\eqref{eq:ratio} to obtain
\[
 D (w_i u_i v_j r_{ij})^2
 \le 2(3/2)^q (P_i\pi_i)(Q_j\rho_j)\frac{u_i v_j}{\mu\nu}.
\]
Take square roots, sum over $(i,j)$ and use Cauchy--Schwarz.
The last factors sum to one and the sum of
$(P_i\pi_i)(Q_j\rho_j)$ is $A_zB_z$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Sum over all positive-mass descriptions. The marking rule is a
probability distribution at every execution, so $\sum_z p_z=ND$.
For a given full Alice view the transcript is fixed. Each possible
mark string gives at most one term for this view in $\sum_z A_z$.
The product prediction for the view sums to one over all strings.
Its total contribution is therefore at most the mass of the view.
Summing over views gives $\sum_z A_z\le ND$, and the identical
argument for Bob gives $\sum_z B_z\le ND$.

By Lemma~\ref{lem:cell} and a second Cauchy--Schwarz inequality,
\[
 \begin{aligned}
 D(ND)^2
   &=D\Big(\sum_z p_z\Big)^2
    \le 2(3/2)^q\Big(\sum_z\sqrt{A_z B_z}\Big)^2\\
   &\le 2(3/2)^q\Big(\sum_z A_z\Big)\Big(\sum_z B_z\Big)
    \le 2(3/2)^q (ND)^2 .
 \end{aligned}
\]
Cancel $(ND)^2$ to get~\eqref{eq:lower} and take logarithms.
\end{proof}

\section{A protocol with one layer of AND calls}\label{sec:upper}

We now give the upper bound. Alice selects positions whose
columns in one matrix sum to her input. In a second matrix,
the selected columns must sum to zero and have no other
nonzero dependence. The second condition gives exactly the
randomness needed to hide the selected answers subject to
their parity.

\subsection{One linear dependence}

Write $[q]=\{1,\dots,q\}$ and let $\one_S\in\F^q$ be the
indicator of $S\subseteq[q]$. Fix integers $q\ge k\ge1$.
For a matrix $H\in\F^{(k-1)\times q}$ call a $k$-set $S$
\emph{good} if
\[
       H\one_S=0,\qquad H\one_U\ne0
                  \quad\text{for }\varnothing\ne U\subsetneq S.
\]
Equivalently, the submatrix $H_S$ on these columns has kernel
spanned by the all-ones vector in $\F^S$.

\begin{lemma}\label{lem:protocol}
Suppose $A\in\F^{m\times q}$ and $H\in\F^{(k-1)\times q}$ are such
that every $x\in\F^m$ equals $A\one_S$ for some good $S$.
Then $L(m)\le q$. Bob needs only $k-1$ uniform random bits.
\end{lemma}
\begin{proof}
Fix one such set $S_x$ for every input and put $z=\one_{S_x}$.
Bob samples $\lambda$ uniformly in $\F^{k-1}$. The two vectors
of inputs to the $q$ ANDs are
\[
                z\qquad\text{and}\qquad
                h=A^\top y+H^\top\lambda .
\]
Alice receives the coordinatewise product. Its parity is
\[
                z^\top h=(Az)^\top y+(Hz)^\top\lambda=x^\top y .
\]
There are no ordinary messages. Bob receives nothing, so his
view at fixed $y,\lambda$ is independent of $x$.

For Alice, put $S=S_x$. The restriction of the mask to $S$ is
$H_S^\top\lambda$. The image of $H_S^\top$ is the orthogonal
complement of $\ker H_S$, hence exactly the even-parity subspace
of $\F^S$. Each point of this image has equally many preimages.
Thus the answers on $S$ are uniform subject to the single
constraint that their sum is $x^\top y$. All other answers are
zero. This gives the required equality of full view distributions.
\end{proof}

\subsection{Finding enough good sets}

We adapt the random basis argument of~\cite[Lemma~6.3]{AGMNO}.
Imposing one specified relation costs a factor of $2^{k-1}$ in
the count. It saves the recursive secure computation of the sum
of the masks.

\begin{lemma}\label{lem:many}
There is an $H\in\F^{(k-1)\times q}$ with at least
$\binom qk/(2\cdot 2^k)$ good $k$-sets.
\end{lemma}
\begin{proof}
Choose the columns independently and uniformly. For $k=1$
every singleton is good. For $k\ge2$ write $r=k-1$ and
order the columns of a fixed $k$-set. The first $r-1$ columns
are linearly independent with probability at least
$1-(2^{r-1}-1)2^{-r}\ge1/2$, by a union bound over their
nonempty subset sums. Given independence, the next column
avoids their span with probability $1/2$. Finally the last
column equals the sum of the preceding $r$ columns with
probability $2^{-r}$. Together these events make the set good.
Its probability of being good is at least
$2^{-r}/4=1/(2\cdot 2^k)$. Sum over the $k$-sets and take
a matrix attaining at least the mean.
\end{proof}

To represent every input we use the following form of the
translation argument of~\cite[Lemma~6.4]{AGMNO}.
\begin{lemma}\label{lem:cover}
Let $q\ge1$ and $G\subseteq\F^q$ with $|G|\ge q2^m$.
There is a linear map $A:\F^q\to\F^m$ with $A(G)=\F^m$.
\end{lemma}
\begin{proof}
We have $m\le q$. Starting with $W=\{0\}$, put
$U=\F^q\setminus(G+W)$. Adjoining a vector $v$ to the span
$W$ replaces $U$ by $U\cap(U+v)$. For uniform $v$ the expected
size of this intersection is $|U|^2/2^q$, by counting each
ordered pair from $U$ once. We can therefore choose $v$ so
that the uncovered fraction is at most the square of its
previous value.

After $q-m$ steps the dimension of $W$ is at most $q-m$ and
the number of uncovered points is at most
\[
 2^q\left(1-\frac{|G|}{2^q}\right)^{2^{q-m}}
       \le 2^q\exp(-|G|/2^m)\le 2^qe^{-q}<1 .
\]
So $G$ meets every coset of $W$. Compose the quotient map with
any linear surjection from $\F^q/W$ to $\F^m$.
\end{proof}

Taking $G$ to be the good indicators in Lemma~\ref{lem:many},
we obtain from Lemmas~\ref{lem:protocol} and~\ref{lem:cover}
the finite sufficient condition
\begin{equation}\label{eq:finite}
        \binom qk\ge 2\cdot 2^k q\,2^m
        \quad\Longrightarrow\quad L(m)\le q .
\end{equation}

\subsection{Choosing the length}

The term $\tfrac32\log m$ in Theorem~\ref{thm:main} comes from
two factors in~\eqref{eq:finite}. The translation argument costs
a factor $q$. Taking a single weight $k=q/3$ in the binomial
sum costs another factor of order $\sqrt q$. We give an explicit
estimate so the result applies at every positive input length.

\begin{lemma}\label{lem:mass}
For $k\ge1$,
\[
                  \binom{3k}{k}\left(\frac4{27}\right)^k
                         \ge\frac{1}{3\sqrt k}.
\]
\end{lemma}
\begin{proof}
Let $p_k$ be the left side. The ratio $p_{k+1}/p_k$ equals
$a/b$ for $a=2(3k+1)(3k+2)$ and $b=9(2k+1)(k+1)$.
Since
\[
                 (k+1)a^2-kb^2=63k^3+126k^2+79k+16>0 ,
\]
the sequence $k p_k^2$ is increasing. Its first term is
$(4/9)^2\ge1/9$.
\end{proof}

\begin{proof}[Proof of the upper bound and limits in Theorem~\ref{thm:main}]
For $q=3k$ the lemma gives
\[
             \frac{\binom qk}{2\cdot 2^k}
                  \ge \frac{(3/2)^q}{6\sqrt k}
                  \ge \frac{(3/2)^q}{6\sqrt q}.
\]
Thus~\eqref{eq:finite} applies if
\begin{equation}\label{eq:width}
                  Cq\ge m+\tfrac32\log q+\log 6 .
\end{equation}
Choose
\[
                  q=3\ceil{\frac{m+\tfrac32\log m+20}{3C}} .
\]
Since $C>1/2$ and $\log m\le m$ for $m\ge1$, we have
$q\le128m$. In particular,
$\tfrac32\log q+\log 6\le\tfrac32\log m+\tfrac32\cdot7+3
\le\tfrac32\log m+20$. This proves~\eqref{eq:width}.
Rounding adds fewer than three calls. A single layer is a
special case of an interactive protocol, so $T(m)\le L(m)$.
Dividing the bounds by $m$ and taking limits proves both
assertions.
\end{proof}

\section{Conclusion and Open Questions}

The leading AND cost of binary inner product is the same with
arbitrary interaction and with a single layer of calls. The proof
leaves an additive gap of order $\log m$. Does every protocol
need a growing number of calls beyond $m/\log(3/2)$? Can interaction save a
logarithmic term over the best single layer?

\appendix
\section{Formal Verification}\label{sec:verification}

In \lean{Lean/InnerProduct.lean} (Lean 4.36.0 with Mathlib),
all names below are in \lean{OneSided}. For $T(m)$ and $L(m)$,
respectively, \lean{worstCost\_bounds} and \lean{cost\_bounds}
give the finite estimates for $m\ge1$ using natural logarithms.
Theorems \lean{worstCost\_limit} and \lean{layerCost\_limit}
give the two limits. The comparison $T(m)\le L(m)$ follows
from \lean{worstCost\_sandwich} and \lean{treeCost\_sandwich}.

\pa{Model}
\lean{Tree} uses public bits as in Section~\ref{sec:model}.
\lean{Protocol.Secure} requires positive normalized laws on the
independent finite tapes, correctness for every record pair
and both fixed-tape privacy equalities. The output is encoded
by $(-1)^{x^\top y}$. Theorems \lean{Tree.execution\_iff}
and \lean{Tree.clip\_secure} justify local replay and removal
of padding beyond the maximum over actual executions.

\pa{Proof}
\lean{Tree.lower\_of\_uses} proves~\eqref{eq:lower} for a secure
protocol using at most $q$ calls. Its main ingredients are \lean{Protocol.replay\_iff},
\lean{Protocol.cost}, \lean{Protocol.alice\_bound} and
\lean{Protocol.bob\_bound}. The proof uses character orthogonality
for Lemma~\ref{lem:rectangle} and sums predictions over all mark
strings. Theorem \lean{Upper.finite\_upper} proves~\eqref{eq:finite},
using translation of the seed for privacy. Theorems
\lean{Upper.layer\_upper} and \lean{Tree.layer\_secure}
give the numerical bound and implement the layer as a tree.

The main imported results concern finite Cauchy--Schwarz,
finite products of sums, quotient dimension, extension of
linear maps and $\log m/m\to0$. See \lean{Verification.md}
for the precise dependencies and the treatment of finite messages.


\begingroup
\small
\begin{thebibliography}{AGMNO26}
\raggedright
\setlength{\itemsep}{3.5pt}

\bibitem[AGMNO26]{AGMNO}
D. Aggarwal, R. Gupta, A. Mukherjee, H. H. Nguyen and M. Obremski.
\href{https://opencryptology.org/2026/3038/versions/20261128T181011Z.pdf}{Beyond the Input-Length Barrier: AND and OT Complexity of Two-Party Computation}.
Cryptology ePrint Archive, 2026/3038, 28 November 2026.

\bibitem[BM03]{BM}
A. Beimel and T. Malkin.
\href{https://eccc.weizmann.ac.il/report/2003/086/download/}{A Quantitative Approach to Reductions in Secure Computation}.
Electronic Colloquium on Computational Complexity, TR03-086, 2003.

\bibitem[NPP20]{NPP}
V. Narayanan, M. Prabhakaran and V. M. Prabhakaran.
\href{https://opencryptology.org/2020/1341.pdf}{Zero-Communication Reductions}.
\emph{TCC 2020}, 274--304, 2020.
Full version, Cryptology ePrint Archive, 2020/1341.

\bibitem[PP14]{PP}
V. M. Prabhakaran and M. M. Prabhakaran.
\href{https://arxiv.org/abs/1206.1282}{Assisted Common Information with an Application to Secure Two-Party Sampling}.
\emph{IEEE Transactions on Information Theory} 60(6), 3413--3434, 2014.

\end{thebibliography}
\endgroup
\end{document}